\documentclass[11pt]{article}
\usepackage[letterpaper,top=1.0in,bottom=1.03in,left=1.08in,right=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{163B59}
\definecolor{sea}{HTML}{086761}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Mingon Kim},pdftitle={An upper bound of seven at minus one for Littlewood polynomials of length 480}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{calculation}[theorem]{Finite calculation}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ep}{\varepsilon}
\newcommand{\sm}[1]{\text{\ttfamily\small #1}}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ind}{\mathbf 1}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{sea}\small\textsc{Research manuscript \enspace / \enspace 20 December 2026}}\\[13pt]
{\color{ink}\LARGE\bfseries An upper bound of seven at \(\boldsymbol{-1}\) for\\[5pt]
Littlewood polynomials of length 480\\[5pt]and order at least thirteen}\\[14pt]
{\large Mingon Kim}\\[2pt]
{\small Independent researcher, Busan, Republic of Korea}
\end{center}
\begin{abstract}
We give a computer-assisted exclusion of simultaneous multiplicities
\(13\) at \(1\) and \(8\) at \(-1\) for a Littlewood polynomial of length \(480\).
It removes the upper endpoint of the interval \(2\leq j\leq8\)
in the Equipow investigation. The proof combines residue counts with
first moments inside residue classes. Integer inequalities with prescribed
class sizes reduce the final calculation to twenty cases, certified by
thirty-three exact inequalities. We also prove restrictions that use only
the order at \(1\). For the seven residue classes, two signed index
sums determine all seven counts. For the eleven classes, the absolute
values of the signed index sums total at least \(4004\). Existence at length \(480\) and order \(13\)
remains open in this work.
\end{abstract}

\section{The endpoint problem}
Give every integer \(i\) from \(0\) to \(479\) one of two signs. Matching the
sizes of the two teams and their sums of like powers up to degree twelve
is equivalent to
\[
 F(X)=\sum_{i=0}^{479}\ep_i X^i,\qquad
 \ep_i\in\{-1,1\},\qquad (X-1)^{13}\mid F(X).
\]
This is the length problem for Littlewood polynomials in the terminology
of Buhler, Golan, Pratt and Wagon \cite{bgpw}. At this length, the Equipow
project \cite{equipow} gives \(2\leq\ord_{-1}F\leq8\). Its unrestricted
upper bound uses the two polynomials on the even and odd positions.
An earlier note \cite{earlier} proves that at the upper endpoint all eight
residue classes modulo eight must split \(30\) to \(30\).
Here we rule out the endpoint itself.

\begin{theorem}[Computer-assisted]\label{t:main}
If \(F\) is as above, then \(\ord_{-1}F\leq 7\).
Equivalently, no Littlewood polynomial of length \(480\) is divisible by
\((X-1)^{13}(X+1)^8\).
\end{theorem}

\noindent
We impose no symmetry on the signs. The bound is one-sided. In particular,
it supplies neither an example with multiplicity seven nor an exclusion of
all polynomials of order thirteen.

\subsection*{What necessarily fails}
Write \(m=\ord_1 F\), \(j=\ord_{-1} F\) and
\[
 F(X)=E(X^2)+XO(X^2),\qquad
 E(Z)=\sum_{i=0}^{239}\ep_{2i} Z^i,\qquad
 O(Z)=\sum_{i=0}^{239}\ep_{2i+1} Z^i.
\]
For \(s\leq m\), \(j\geq s\) is equivalent to \((Z-1)^s\) dividing both
\(E\) and \(O\). Indeed one may separate even and odd terms after division
by the even polynomial \((X^2-1)^s\). The derivatives at \(1\) express
falling factorial moments, which span the same space as ordinary powers
of the corresponding degrees. Thus if all global moments through degree
twelve match, some power of degree at most seven fails on the even
positions and fails by the opposite amount on the odd positions.

\begin{corollary}\label{c:first}
Put \(\Delta_k=\sum_{i\ {\rm even}}\ep_i i^k\), with \(i^0=1\).
Under the hypotheses of Theorem~\ref{t:main}, its first nonzero term
has index \(j\in\{2,\ldots,7\}\) and belongs to \(2^{14}j!\,\Z\).
\end{corollary}
\begin{proof}
The lower bound on \(j\) is from \cite{equipow}. Since \(m>j\), the
degree-\(j\) Taylor coefficients of \(E,O\) at \(1\) are opposite, say
\(U,-U\), and the degree-\(j\) coefficient of \(F\) at \(-1\) is
\(2(-2)^jU\ne0\). Hence \(\Delta_j=2^j j!U\).
We have \(F(\mathrm i)=0\) by the argument below for \(D_4\). Write
\(F=(X-1)^{13}(X+1)^j(X^2+1)Q\). Modulo two the multiplicity of \(F\)
at \(1\) is \(31\), since \(480=32\cdot15\). Thus \(Q(-1)\) is even.
Comparing coefficients gives \(2(-2)^jU=-2^{14}Q(-1)\), as required.
\end{proof}

\subsection*{Organization}
Sections~\ref{sec:counts}--\ref{sec:end} prove the main result.
The proof uses two finite reductions with different costs. We give the
input conditions, the inequalities that permit discarding a case and
the boundaries between computations. Section~\ref{sec:original} returns
to the original order condition alone. The appendices collect more
general lifting arguments, consequences for the surviving endpoint,
and instructions for replaying the computations.

\section{Counts and positions}\label{sec:counts}
For any polynomial with integer coefficients \(f_i\), set
\[
 D_q(r)=\sum_{a\ge0} f_{r+qa},\quad
 T_q(r)=\sum_{a\ge0} a f_{r+qa},\quad
 U_q(r)=\sum_{a\ge0} a^2 f_{r+qa},\quad
 S_q(r)=rD_q(r)+qT_q(r)
\]
for \(0\le r<q\), with missing coefficients zero. Thus \(S_q(r)\)
is the signed sum of the original indices. We use the same notation
for vectors and their polynomials of degree below \(q\).
Writing \(z=X^q-1\) gives the identity
\begin{equation}\label{eq:jet}
 F(X)=D_q(X)+zT_q(X)+z^2\sum_{r<q}\frac{U_q(r)-T_q(r)}2 X^r+\cdots .
\end{equation}
This follows by expanding \(X^r(1+z)^a\). Each coefficient vector can
therefore be obtained by monic division. In particular, \(D_q=0\) is
equivalent to \(X^q-1\mid F\). For signs, a class of size \(n\)
contains \(k=(n+D_q(r))/2\) positive signs. When \(D_q(r)=0\),
\(\abs{T_q(r)}\leq n^2/4\) by placing all positive signs last or first.

\begin{lemma}[Prime counts]\label{l:prime}
Let \(p\) be prime and suppose \((X-1)^m\mid F\), with \(m\geq1\).
Write \(m-1=k(p-1)+b\), \(0\le b<p-1\). Then
\[
 p^k\mid D_p(r),\quad \sum_r D_p(r)=0,\qquad
 \sum_r \binom rh D_p(r)/p^k\equiv0\pmod p\quad(0\le h\le b).
\]
If \(m<p\), \(D_p\bmod p\) is polynomial in \(r\) of degree at most \(p-1-m\).
\end{lemma}
\begin{proof}
Put \(y=X-1\). In \(\Z[X]/(X^p-1)\), \(y^p=pyV\) for an integral
polynomial \(V\). Consequently \(y^m=p^ky^{b+1}V^k\).
After division by \(p^k\) and reduction modulo \(p\), the ambient
relation is \(y^p=0\), giving the displayed moments. When \(m<p\),
these \(m\) independent equations have nullity \(p-m\).
The power sums of \(\F_p\) of degrees \(0,\ldots,p-2\) vanish, so the
evaluation space in the statement lies in the kernel and has its full
dimension. This is the prime residue condition of \cite{bgpw}.
\end{proof}

For \(m\ge13\), the lemma gives \(D_3=D_5=0\) by the bounds
\(729>160\) and \(125>96\). Also \(2^{13}\mid F(-1)\), hence \(F(-1)=0\).
To see \(D_4=0\), remove \((X-1)^{13}(X+1)\). The quotient has the factor
\((X+1)^2\) modulo two by the multiplicity \(31\) above. Its value at
\(\mathrm i=\sqrt{-1}\) is therefore in \(2\Z[\mathrm i]\).
Since \((\mathrm i-1)^{13}(\mathrm i+1)\) is \(128\) times a Gaussian unit,
both coordinates of \(F(\mathrm i)\) are multiples of \(256\). Each has
magnitude at most \(240\), so both vanish. This gives all four fourth
roots of unity as zeros.

\subsection*{A rule for checking linear congruences}
If a monic integral polynomial \(A\) of degree \(a\) divides \(F\), obtain
\(q_0\) by dividing \(1+\cdots+X^{479}\) by \(A\) over \(\F_2\) and
lifting the quotient to coefficients \(0,1\). Every admissible \(F\) is
in the affine family
\begin{equation}\label{eq:affine}
 A q_0+\sum_{\ell=0}^{479-a} z_\ell\,2X^\ell A,\qquad z_\ell\in\Z .
\end{equation}
Indeed the integral quotient has a unique reduction modulo two. Check an
affine congruence at the base point and its homogeneous part on each
displayed shift. This tests every member of the family, even when the
congruence divides known multiples by a fixed integer before reducing.

\section{A separation test with prescribed counts}\label{sec:sep}
Suppose \(M\ep=b\) lists the conditions already imposed. For
\(w_i=(M^{\mathsf T}\lambda)_i\) any choice of multipliers gives
\begin{equation}\label{eq:cut}
 \lambda^{\mathsf T}b\leq \sum_i|w_i|.
\end{equation}
There is a useful improvement when the next table prescribes \(k_r\)
positive signs in class \(C_r\). Order each class by decreasing weight and set
\begin{equation}\label{eq:quota}
 B_r(k)=2\sum_{\ell=1}^{k} w_{r,\ell}-\sum_{i\in C_r}w_i .
\end{equation}
Then \(\lambda^{\mathsf T} b\leq\sum_r B_r(k_r)\), since exchanging
a smaller selected weight for a larger unselected weight can only
increase the total. A single vector of multipliers can now test many
extensions. Equipow \cite{equipow} uses this same ordering at eleven
to bound the derivative at \(-1\). For example, weights \(8,3,1\) with one positive sign
contribute at most \(4\), compared with \(12\) without that count.

\paragraph{Integer rule.}
The first \(21\) rows are the Chebyshev polynomials \(C_0,\ldots,C_{12}\)
at \(t_i=(2i-479)/479\) and \((-1)^i C_0,\ldots,(-1)^i C_7\).
All have target zero. Their bounded size improves conditioning.
Other rows are class indicators or rational multiples of centered
position weights. If \(Z_{hi}\) represents \(L M_{hi}\) with error
at most \(\eta_h/2\), put
\[
 W=Z^{\mathsf T}\lambda,\qquad
 B=L\lambda^{\mathsf T}b-240\sum_h\eta_h|\lambda_h|.
\]
We discard a row only for \(B>\sum_i|W_i|\) or for \(B>\sum_r B_r(k_r)\)
computed with \(W\). Indeed \(W^{\mathsf T}\ep\ge B\) by the triangle
inequality. The same test applies after fixing individual signs, with
their actual contribution replacing the corresponding absolute values.
Rounding the Chebyshev entries at scale \(32768\) and then multiplying
by \(81\) uses \(\eta_h=81\), never \(1\). Exact rows use \(\eta_h=0\).
Numerical linear algebra proposes multipliers. A failed proposal leaves
the candidate in the list. Coding-theoretic work on arithmetic
conditions and duality \cite{kang,dual} motivated the experiments.
Reusing earlier multipliers gave no consistent speedup.

\paragraph{Loss bound for a prime extension.}
For a new modulus \(p\), let
\(B^*_r=\max_k B_r(k)\), and put \(A=\sum_r B^*_r-B\).
If \(A<0\) the whole extension is impossible. For a fixed residue of
\(D_p(r)\) modulo \(p\), define its loss as the minimum of
\(B^*_r-B_r(k)\) over compatible counts. The sum of these losses must
be at most \(A\). For \(p=17,19\), respectively, \(K=p-13=4,6\)
consecutive values along any cyclic arithmetic progression of nonzero
step determine the full residue polynomial by Lemma~\ref{l:prime}.
Take \(G=\lfloor p/K\rfloor\) disjoint blocks of length \(K\).
One of these blocks must lose at most \(\lfloor A/G\rfloor\).
Enumerate possible values on each such block, keeping a vector at its
first qualifying block. Interpolation and enumeration of all lifts
\(2k-n_r\) then give every compatible choice. This is the main saving
over a direct loop on \(19^6\) vectors for every parent.
For a fast preliminary test, replace each loss \(a\) by
\(\min(255,\lfloor255a/(A+1)\rfloor)\). A total of at least \(255\)
rules out the vector, since a true total at most \(A\) would give a
scaled sum strictly less than \(255\). Final comparisons use unscaled integers.

\section{Reducing the initial tables}\label{sec:initial}
We now assume \(m\ge13,\ j\ge8\) and derive a contradiction.
The following reductions are necessary conditions. A surviving table
need not arise from an assignment of signs.

\subsection{The first counts}
By Lemma~\ref{l:prime} the three class sums of either half at modulus
three are even multiples of \(27\) in \([-80,80]\).
A nonzero triple would be a permutation of \((54,-54,0)\), contrary
to the first binomial moment after division by \(27\). Thus \(D_6=0\).
Applying the lemma to the full polynomial at seven gives
\begin{equation}\label{eq:seven}
 D_7=49(\delta_0,\delta_1,\delta_2,\delta_3,0,0,0),\qquad
 \delta_r=\pm1,\qquad\sum\delta_r=0 .
\end{equation}
Indeed, the class sizes are four \(69\)'s and three \(68\)'s.

For odd \(p\) and \(m\ge p+1\), use
\(P_r(t)=(t-r)^p-pt\). The binomial theorem and Fermat's theorem give
\[
 P_r(a+pt)\equiv P_r(a)-p^2t\ind_{a=r}\pmod {p^3},
 \qquad 0\le a,r<p .
\]
It follows that
\begin{equation}\label{eq:jetprime}
 p^2 T_p(r)\equiv\sum_{a=0}^{p-1}P_r(a)D_p(a)\pmod {p^3}.
\end{equation}
For a class occupied by only one sign the left side is known. Following
\cite{equipow}, apply the test at \(p=7\) to each half at every such
class, filtering the half profiles from Lemma~\ref{l:prime}.
Interleaving the two halves and requiring \eqref{eq:seven} gives
twenty \(D_{14}\) vectors. We may reverse the indices and exchange
the signs independently. These operations preserve both orders,
since reflection replaces \(F\) by \(X^{479}F(X^{-1})\).
Their orbits have eight lexicographically least representatives.
No individual sequence is assumed invariant.

\begin{table}[ht]
\centering\small
\caption{Initial representatives, listed as \(D_{14}/7\). Indices use
the zero-based numbering of the companion. The last column records
the choices for the pair in \eqref{eq:4} after the early exclusions.
Here \(*\) allows \((0,0)\) and all four pairs in \(\{-1,1\}^2\).}
\label{tab:initial}
\setlength{\tabcolsep}{4.1pt}
\begin{tabular}{r@{\hspace{10pt}}rrrrrrr@{\hspace{11pt}}rrrrrrr@{\hspace{10pt}}c}
\toprule
&\multicolumn{7}{c}{Residues 0 through 6}&\multicolumn{7}{c}{Residues 7 through 13}&\\
ID&0&1&2&3&4&5&6&7&8&9&10&11&12&13&\((u,v)\)\\\midrule
0&$-5$&3&$-3$&3&$-2$&0&2&$-2$&4&$-4$&4&2&0&$-2$&$(0,0)$\\
1&$-3$&$-5$&5&3&$-2$&0&$-2$&$-4$&$-2$&2&4&2&0&2&$(0,0)$\\
2&$-3$&$-3$&3&3&$-2$&$-4$&$-2$&$-4$&$-4$&4&4&2&4&2&$\varnothing$\\
3&$-3$&$-3$&3&3&0&0&0&$-4$&$-4$&4&4&0&0&0&$*$\\
4&$-3$&$-3$&3&3&2&4&2&$-4$&$-4$&4&4&$-2$&$-4$&$-2$&$\varnothing$\\
5&$-3$&3&$-3$&3&$-2$&$-2$&$-2$&$-4$&4&$-4$&4&2&2&2&$(0,0)$\\
6&$-3$&3&$-3$&3&0&2&0&$-4$&4&$-4$&4&0&$-2$&0&$*$\\
7&$-3$&3&3&$-3$&$-2$&$-2$&0&$-4$&4&4&$-4$&2&2&0&$(0,0)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Four, eight and sixteen}
We use \(D_8=0\) from \cite{earlier}. Here are details allowing that
input to be checked. In \(\Z[\zeta_8]\) put \(\pi=1-\zeta_8\).
Then \((2)=(\pi^4)\), by factoring \(\Phi_8(1)=2\).
Divide out \((X-1)^{13}(X+1)^8(X^2+1)\). The quotient has a zero of
order \(8\) at \(1\) modulo two, so its value at \(\zeta_8\) is divisible
by \(2\). The three removed factors contribute orders \(13,8,2\)
in \(\pi\). Thus \(F(\zeta_8)=2\sum_{r<4}D_8(r)\zeta_8^r\)
is divisible by \(\pi^{27}\). The four coordinates after division by two
are multiples of \(32\), and modulo two their quotients by \(32\)
form a multiple of \((X+1)^3\). Since each has magnitude at most \(60\)
before division, the only alternative to zero has all four magnitudes
\(32\). The verification in \cite{earlier} normalizes \(D_8(0)=32\).
For either half, every subset of classes modulo four must fit within
its intersections with the prescribed classes modulo seven. For each
column the contribution is bounded by the smaller of its required
positive count and its intersection size. These cuts and the \(2508\)
choices of \(D_{13}\) leave \(50160\) cases. The archived \(5810\)
separating inequalities leave two, both excluded upon introducing
\(D_{11}\). The companion includes that checker.

Now \(D_8=0\) gives the additional factors \(X^2+1\) and \(X^4+1\)
beyond the prescribed orders. Use \eqref{eq:affine} with
\[
 A_0=(X-1)^{13}(X+1)^8(X^2+1)(X^4+1).
\]
We obtain
\begin{align}
 T_4&=1024(u,v,-u,-v),\qquad u\equiv v\pmod2,\label{eq:4}\\
 D_{16}(i+8)&=-D_{16}(i),\quad D_{16}(i)\equiv4\pmod8
                  \quad(0\le i<8).\label{eq:16}
\end{align}
There is more information. Put \(e_i=(D_{16}(i)-4\binom7i)/8\). Then
\begin{equation}\label{eq:pattern}
 \left(\sum_{i=0}^7\binom ih e_i\right)_{h=0}^4
 \equiv(0,0,0,u,(u+v)/2)\pmod 2 .
\end{equation}
For clarity, an explicit check of all three relations takes the following
short form. For each of \(A_0q_0\) and \(2X^\ell A_0\) for
\(0\le\ell<453\), sum its coefficients by residue, then sum again
with weights \(\lfloor i/4\rfloor\) modulo four. Check \eqref{eq:4},
and check divisibility of \(D_{16}(i)-4c\binom7i\) by eight with
\(c=1\) on the base and \(c=0\) on shifts. Divide by eight and check
\eqref{eq:pattern} using this numerator. These integer checks are
in \sm{annihilator19.py}. The first five columns of the binomial
system are triangular with diagonal one. Thus for fixed \(u,v\) the
eight bits \(e_i\bmod2\) have eight patterns. For each bit there are
four values of \(D_{16}(i)\) in \([-30,30]\), giving \(8\cdot4^8\) tables.

\subsection{The two odd-prime position constraints}
First \(D_{10}=0\) follows by the finite test below. With that result,
\(F\) is divisible by
\[
 A_1=A_0(1+X^2+X^4)(1+X^2+X^4+X^6+X^8).
\]
The added factors supply the remaining roots of \(X^6-1\) and \(X^{10}-1\).
Applying \eqref{eq:affine} to \(A_1\), of degree \(39\), yields
\begin{align}
 D_9&\equiv0\pmod9,\qquad Y_r=D_9(r+3)+2D_9(r+6),\nonumber\\
 T_3&=972a,\qquad \sum a_r=0,\qquad a_r\equiv a_s\pmod3,\label{eq:T3}\\
 T_3(r)-T_3(s)&\equiv81(Y_r-Y_s)\pmod{4374}.\label{eq:link}
\end{align}
These also follow from Appendix~\ref{app:lift}.
The bound \(6400\) for \(|T_3(r)|\) gives \(43\) choices for \(a\).
For \(D_9\), the three entries in each column \(r,r+3,r+6\) sum to
zero. The sizes are \(54,53,53\), so division by nine gives
\((-v-w,v,w)\) with \(v,w\in\{-5,-3,-1,1,3,5\}\) and \(|v+w|\le6\).
Thus there are \(30^3\) choices.

\begin{calculation}[Initial exclusions]\label{f:early}
Every solution is represented by one of the fourteen choices in the last
column of Table~\ref{tab:initial}, with \(D_{10}=0\). The remaining lists
for \(D_{11},D_{13},(D_9,T_3)\) have sizes \(214,2508,736\), respectively.
\end{calculation}

\begin{proof}[Verification]
Here and below the finite steps mean exhaustive loops with the tests in
Section~\ref{sec:sep}. The early calculation is reproduced by
\sm{init.py}. The following details specify the ranges and the order
of dependence.
\begin{enumerate}
\item Apply Lemma~\ref{l:prime} to both halves at five, requiring
\(D_{10}(i)+D_{10}(i+5)=0\). There are thirty nonzero tables. Cross
them with the eight representatives above. The integer tests in
\sm{verify\_ten.py} eliminate the \(240\) combinations after refinement.
With \(D_{10}=0\), \sm{verify\_four.py} eliminates representatives
\(2,4\), the two with six entries of absolute value \(28\).
\item Apply the prime condition to \(D_{11}\). There are \(14892\)
vectors. The first seven classes have size \(44\), the last four size
\(43\). Equation~\eqref{eq:jetprime} leaves \(254\) vectors involving
a full class, all excluded by \sm{no44.py}. Among the \(586\) without
one, \sm{atmost.py} excludes the \(372\) vectors with two or more
magnitudes \(33\) other than
\(\pm(0,0,0,0,0,0,0,-11,33,-33,11)\).
At thirteen the sizes are \(37\) in twelve classes and \(36\) in one.
The entries are \(\pm13\) in the first twelve, and \(0,\pm26\) in the
last. Requiring sum zero leaves \(2508\).
\item Initially \(|u|,|v|\le3\) by the class-size bound. The tests
\sm{axes.py} and \sm{flat.py} exclude \(\max(|u|,|v|)\ge2\) and
the four nonzero pairs for representatives \(0,1,5\), respectively.
Equal parity is essential here.
\item In \eqref{eq:T3} the maxima \(6,5,4,3\) are eliminated by
\sm{thirds.py}. This leaves \(a=0\) and the six signed permutations
of \((1,1,-2)\). The link \eqref{eq:link} pairs each compatible
\(D_9\) with at most one \(a\). To see uniqueness, subtract two
putative triples. Every pairwise difference of the change is divisible
by \(9\), since \(4374/\gcd(4374,972)=9\). Its magnitude is at most
\(8\), so the change is constant and has sum zero.
The programs \sm{map9.py} and \sm{high9.py} exclude
\(\sum_r(D_9(r)/9)^2\ge42\). The sum is \(2\bmod4\) by the six odd
entries. Enumerating the remaining vectors gives \(82\) for \(a=0\)
and \(109\) for each other \(a\). Finally \sm{joint.py} excludes
nonzero \(u,v\) at representative \(7\).
\end{enumerate}
All residual lists are rebuilt independently of their order in
\sm{tables19.py}. None of these tests requires the conclusion of
Theorem~\ref{t:main}.
\end{proof}

\section{Completion of the exclusion}\label{sec:end}

\subsection{From the initial lists to the two large prime tests}
For each initial choice set the targets of \(D_5,D_6,D_8,D_{10}\)
to zero. Use the first two components of \(T_3/81\) and the first
two of \(T_4/32\) in addition to the class counts. For instance,
the \(T_4\) rows have entries
\[
 \frac{2\lfloor i/4\rfloor-119}{128}
 \bigl(\ind_{i\equiv r\ (4)}-\ind_{i\equiv r+2\ (4)}\bigr)
 \qquad (r=0,1).
\]
They have the stated targets by \eqref{eq:4}. Omit the two \(T_3\)
rows until the \(D_9\) stage. When active, they use weights
\((2\lfloor i/3\rfloor-159)/162\) in their classes.

\begin{calculation}\label{f:middle}
The list after adjoining \(D_{19}\) can be reduced to \(46775\) rows
of length \(175\) without losing the orbit of any solution.
\end{calculation}

\begin{proof}[Verification]
The first product contains \(14\cdot214\cdot2508=7513968\) rows.
The \(1137750\) retained pairs generate \(1137750\cdot736=837384000\)
triples. For each parent, apply \eqref{eq:quota} with the child counts,
then \eqref{eq:cut} with the child equalities included. The prefix
checker searches for a strict inequality for every omitted choice.
This leaves \(7009813\) rows.

For the involution \(\ep'_i=-\ep_{479-i}\), class counts change by
\(D'_p(r)=-D_p((479-r)\bmod p)\). When \(p\mid480\) and \(D_p=0\),
\(T'_p(r)=T_p(p-1-r)\). Hence \((u,v)\) changes to \((-v,-u)\).
A row is set aside only on checking that its transformed row occurs
in the retained list. There are \(3131547\) such removals and \(3878266\)
inputs to the next calculation.

For \(D_{22}\), choose the eleven even entries \(D_{22}(2r)\).
The remaining entries are fixed by \(D_{11}\).
Modulo eleven these even entries form a polynomial of degree at most
two by Lemma~\ref{l:prime} for \(E\). Loop over the first three values,
continuing by zero third differences. Test every lift within both class
capacities, requiring \(120\) even positive signs in total. Next generate
\(D_{16}\) by \eqref{eq:pattern}. For \(D_{17},D_{19}\) use the loss
bound and respectively fourth and sixth differences. Lift every
component to all counts in range, requiring \(240\) positive signs.
The columns below count extensions at two different points of a stage.
\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Added table & Parents & After count bounds & After separation\\
\midrule
\(D_{22}\)&3,878,266&231,899,218&15,411,801\\
\(D_{16}\)&15,411,801&1,134,385,132&45,267,916\\
\(D_{17}\)&45,267,916&3,754,677,796&5,573,988\\
\(D_{19}\)&5,573,988&1,028,445,161&46,775\\
\bottomrule
\end{tabular}
\end{center}
The prime tests append \(17+19\) entries to \(139\) stored coordinates.
The initial \(21\) zero targets are included in these lengths.
The calculation was divided into \(7580\) disjoint slices, with
\(100963\) recorded subintervals for the last two tests. The audit
matched the beginning and end of every interval to the corresponding
parent list. The companion stores the complete output of this calculation.
\end{proof}

\subsection{Two refinements and two first moments}
For \(p=13,9\), pair classes \(r=2a\) and \(s=(2a+p)\bmod 2p\).
If there are \(h\) positive signs in their union, a choice of \(k\)
in the even class fixes the other count at \(h-k\). Formula~\eqref{eq:quota}
then uses the single score \(B_r(k)+B_s(h-k)\). For \(D_{26}\)
generate the even entries modulo \(13\) as the evaluations of
all polynomials of degree at most four, and lift in range.
For \(D_{18}\), the even entries are multiples of three and have
forty positive signs in each triple with fixed residue modulo six.
Indeed apply the prime-square argument of Appendix~\ref{app:lift}
at three to \(E\), using \(D_6=0\), and likewise to \(O\).

The final two target vectors are \(T_6/54\) and \(T_5/100\).
Precisely, the necessary conditions used are
\begin{align}
 T_6(r)&=54z_r,\quad |z_r|\le29,\quad
 \sum_{r\ {\rm even}}z_r=\sum_{r\ {\rm odd}}z_r=0,\nonumber\\
 108(z_r+z_{r+3})&=T_3(r)\quad(0\le r<3),\label{eq:6}\\
 54z_r&\equiv9\bigl(D_{18}(r+6)+2D_{18}(r+12)\bigr)\pmod{81},\nonumber\\
 T_5(r)&=100w_r,\quad |w_r|\le23,\quad
 \sum_r w_r=0,\quad w_r\equiv w_s\pmod5.\label{eq:5}
\end{align}
For \eqref{eq:6}, split the position index in \(T_3\) according to parity.
The constant term vanishes by \(D_6=0\). The congruence is the strengthened
prime-square relation for each half with \(p=3,k=1\).
Its right side is divisible by \(27\), and \(T_6\) is even because
\(0+\cdots+79\) is even. Equation~\eqref{eq:5} follows from the
doubled-class lemma below. These identities can also be checked on the
base and \(441\) shifts of \(A_1\). The size bounds are the integer
parts of \(1600/54\) and \(2304/100\).

\begin{calculation}\label{f:last}
All \(46775\) rows from Finite calculation~\ref{f:middle} are impossible.
\end{calculation}
\begin{proof}[Verification]
Here is a direct replay on that list, avoiding a merge with an earlier
search. Generate \(D_{26}\), then \(D_{18}\), as just described. In
\eqref{eq:6} choose \(z_0,z_2\) in \([-29,29]\). Find \(z_4\)
from the even sum and the other three values from the pair equations.
Check all the remaining bounds and congruences. In \eqref{eq:5}
choose the common residue and the first four entries, then compute
the fifth as the negative sum. This gives \(23751\) vectors per parent.
The last two rows use weights \((2a-79)/108\) and \((2a-95)/200\)
within the respective classes, with position \(a\).
\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Added condition & Parents & Tested individually & Retained\\
\midrule
\(D_{26}\)&46,775&1,183,237&270\\
\(D_{18}\)&270&51,018&57\\
\(T_6\)&57&7,041&24\\
\(T_5\)&24&570,024&20\\
\bottomrule
\end{tabular}
\end{center}
The first two rows count individual tests after the count bounds.
Before those bounds there are \(9211724672\) and \(44921250\) extensions.
For each of the final twenty vectors, the companion supplies a binary
tree. An internal node chooses one as yet unfixed index \(i\) and has
both children \(\ep_i=-1,+1\). A leaf supplies an integer vector
\(\lambda\). If \(I\) is the set of fixed positions and \(s_i\)
their signs, the exact check at a leaf is
\begin{equation}\label{eq:terminal}
 \lambda^{\mathsf T}b>
 \sum_{i\in I}s_i(M^{\mathsf T}\lambda)_i+
 \sum_{i\notin I}|(M^{\mathsf T}\lambda)_i|.
\end{equation}
All entries become integers on multiplication by
\(479^{12}\cdot128\cdot81\cdot25\). The checker recomputes the
Chebyshev terms by the recurrence \(C_{k+1}=2tC_k-C_{k-1}\).
Twelve trees have one leaf, four have two, three have three and
one has four. All \(33\) strict inequalities hold. Nineteen target
vectors match directly. The last uses the verified involution, now
also reversing \(T_6\) and \(T_5\). The signs at every branch are
exhausted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Any counterexample would have an orientation represented in Finite
calculation~\ref{f:early}. The count and position identities preserve
at least one representative through Finite calculation~\ref{f:middle}.
But Finite calculation~\ref{f:last} rules out all such representatives.
\end{proof}

\paragraph{Cross-check.}
An earlier enumeration used more constraints at intermediate stages
and produced \(27411\) distinct rows at \(D_{19}\). Of the \(46775\)
above, \(8853\) occurred directly in that list and \(18558\) were
reflections with sign exchange. Of the remaining \(19364\), three
survived \(D_{26}\) and none survived \(D_{18}\) in the separate check.
These figures are an overlap comparison. Adding the two runs would
count cases twice. Some routines and initial data were shared.

\section{Restrictions with no extra multiplicity hypothesis}\label{sec:original}
We return to \(m\ge13\) alone. The previous contradiction makes it
important to distinguish deductions that continue to restrict the
original problem. The next results do so without assuming \(j\ge8\).

\subsection{Recovering seven counts from two sums}
\begin{lemma}\label{l:twojet}
Let \(p\) be an odd prime. For two integral polynomials vanishing to
order at least \(2p-1\) at \(1\) with identical \(D_p\), write \(\delta\)
for the difference of their statistics. There are \(u,v\in\F_p\) with
\[
 \delta T_p(r)\equiv pu\pmod{p^2},\qquad
 \delta U_p(r)\equiv 2ru+v\pmod p.
\]
All \(p^2\) pairs occur when degree and coefficient size are unrestricted.
\end{lemma}
\begin{proof}
Their difference is \((X^p-1)G\), \(G=y^{2p-2}B\), \(y=X-1\).
By shifting positions, \(\delta T_p=D_p(G)\) and
\(\delta U_p=2T_p(G)+D_p(G)\). Modulo \(X^p-1\),
\(y^{2p-2}\equiv-py^{p-1}\pmod{p^2}\), since all the terms after
the first in the reduction of \(y^p\) acquire an additional \(p\).
As \(y^{p-1}\equiv\sum_{r<p} X^r\bmod p\),
\(\delta T_p(r)\equiv-pB(1)\pmod{p^2}\).
Modulo \(p\), \(G=(X^p-1)y^{p-2}B\), and the coefficients of
\(y^{p-2}\) at \(X^r\) are \(-(r+1)\) for \(0\le r<p\).
Cyclic convolution gives \(u=-B(1)\), \(v=2(B'(1)-B(1))\).
A linear \(B\) realizes any desired pair.
\end{proof}

\begin{theorem}\label{t:recover}
For \(m\ge13\), the two signed index sums \(S_7(4),S_7(5)\)
determine all of \(D_7\). At most one of the seven index sums is zero.
Moreover
\[
 \max_{4\le r\le6}|S_7(r)|\ge70,\qquad
 \sum_{r=4}^6|S_7(r)|\ge168.
\]
Knowing in addition the signed sum of squares in class \(4\) determines
every class power sum, of every positive degree, modulo \(343\).
\end{theorem}
\begin{proof}
For each of the six vectors in \eqref{eq:seven}, write \(D=D_7\).
An integral reference polynomial with these counts is
\[
 F_0=D(X)+(X^7-1)\sum_{h=0}^{11} c_h y^h,\qquad
 c_{k-1}=-\frac{\sum_r\binom rk D(r)+
                \sum_{h=0}^{k-2}\binom7{k-h}c_h}{7}\quad(1\le k\le12).
\]
These divisions are exact for the six vectors, as is also implied
by the existence of \(F\). This makes \(F_0\) vanish through degree
twelve in \(y\). The recurrence gives the following small table,
with negations supplying the other three rows. The last two columns
are lower bounds for the maximum and sum of absolute values.
\begin{center}
\small
\begin{tabular}{cccrr}
\toprule
\(\delta_0,\ldots,\delta_3\) & \(T_7(4,5,6)\bmod49\) for \(F_0\)
& \(U_7(4,5,6)\bmod7\) for \(F_0\)&Max.&Sum\\
\midrule
\(++--\)&\(38,24,38\)&\(3,3,3\)&70&168\\
\(+-+-\)&\(19,47,19\)&\(5,5,5\)&112&210\\
\(+--+\)&\(14,28,42\)&\(5,0,0\)&98&196\\
\bottomrule
\end{tabular}
\end{center}
In these classes \(S_7(r)=7T_7(r)\).
The pair \((T_7(4)\bmod7,(T_7(5)-T_7(4))\bmod49)\)
is invariant under Lemma~\ref{l:twojet}. Its values are
\((3,35),(5,28),(0,14)\) and their negatives, all distinct.
The first two rows have no zero among the last three positions modulo
seven. In the third row the three residues modulo \(49\) remain distinct.
For each \(u=0,\ldots,6\) add \(7u\) to each displayed first moment,
choose the least absolute even representative modulo \(49\), and multiply
by \(7\). Taking the minima gives the two bounds. Evenness follows
from \(0+\cdots+67=2278\). In each of the first four classes the
smallest \(59\) numbers already outweigh the largest ten.

The first sum determines \(u\) after the counts have been found.
The extra square sum is \(56T_7(4)+49U_7(4)\), determining \(v\).
For the general power expand \((r+7a)^k\) and retain just the first
three terms modulo \(343\). They use \(D_7\), \(T_7\bmod49\) and
\(U_7\bmod7\), respectively.
\end{proof}

\subsection{A lower bound for eleven class sums}

\begin{theorem}[Computer-assisted]\label{t:4004}
If \(m\ge13\), then
\[
                    \sum_{r=0}^{10}|S_{11}(r)|\ge4004.
\]
\end{theorem}
\begin{proof}
Abbreviate the four statistics for modulus eleven as \(D,T,U,S\).
If the assertion fails, \(\sum S=0\) implies that the positive part
and the absolute negative part are each at most \(2001\). In a class of
size \(n\) with \(k=(n+D(r))/2\), the minimum possible signed sum is
\(rD(r)+11(2\binom k2-\binom n2)\).
For \(D(r)\ge33\) this exceeds \(2001\), and for \(D(r)=22\) it is
at least \(1210\). Thus the first seven entries can have at most one
\(22\) and one \(-22\), with all others zero. The last four are
\(\pm11\). Applying the sum and two binomial moments of
Lemma~\ref{l:prime} to the at most \(8^2 2^4\) choices leaves,
up to negation,
\[
                 D=(0,0,-22,0,22,0,0,11,11,-11,-11).
\]
For each class enumerate the sum \(a\) of the \(k\) positive positions
between \(\binom k2\) and \(\binom n2-\binom{n-k}2\).
Use \(T(r)=2a-\binom n2\) and \eqref{eq:jetprime}.
Keeping both parts of the signed sum at most \(2001\) and total zero
leaves \(290\) vectors \(S\).

Define
\[
 U_*=-\frac1{121}\sum_a(a^2D(a)+22aT(a)),\qquad
 V_r=\sum_a\big((a-r)^{12}D(a)+132(a-r)^{11}T(a)\big).
\]
The second moment gives \(U_*=\sum U(a)\). Expanding the vanishing
moment of \((i-r)^{12}\) modulo \(11^4\) gives
\[
  11^3\mid V_r,\qquad U(r)\equiv U_*+2V_r/11^3\pmod{11}.
\]
Indeed the quadratic term is \(6\cdot 11^3\) times the sum of \(U(a)\)
over \(a\ne r\), modulo \(11^4\), and \(6^{-1}=2\bmod11\).
Requiring the residues to sum to \(U_*\) leaves \(26\) vectors.
In classes \(2\) and \(4\) the minority consists of eleven indices.
Enumerate their increasing positions from \(0,\ldots,43\), discarding
partial choices whose remaining sum lies outside its attainable
interval. Test \(T\) and \(U\bmod11\). This leaves six signed-sum
vectors and \(76\) choices including the signs on those \(88\) cards.
The frequencies by \(\sum|S(r)|\) are
\[
\begin{array}{c|rrrrrr}
\text{sum}&3696&3828&3894&3916&3938&3960\\
\text{frequency}&2&10&2&22&38&2 .
\end{array}
\]
Apply the six choices in \eqref{eq:seven} and the \(2508\) unrestricted
\(D_{13}\)'s. The fixed-sign form of \eqref{eq:quota} or \eqref{eq:cut}
excludes all but five of \(76\cdot6\cdot2508=1143648\) choices.
Extending those by the unrestricted \(27000\) vectors \(D_9\) gives
\(135000\) further tests and no survivors.
The verifier \sm{extra/verify4004.py} uses arbitrary-precision integers
with denominator \(256\cdot479^{12}\). Only the global thirteen moments
and their consequences enter these tests.
\end{proof}

\subsection{What can be read from six of thirteen classes}
The following identity is useful beyond length \(480\).
For a modulus \(q\) write \(M_{h,q}(r)=\sum_a\binom ah f_{r+qa}\).
These are the coefficient polynomials in the expansion
\eqref{eq:jet}.

\begin{proposition}[Differentiating the class data]\label{p:diff}
Let \(q=p\ell\), \(p\) prime, and suppose
\((X^\ell-1)^{sp}\mid F\) in \(\Z[X]\), where \(s\ge1\).
For \(0\le h\le s\), \(p^{s-h}\) divides \(M_{h,q}\) componentwise.
For fixed \(0\le r<\ell\) interpolate the values
\(M_{h,q}(r+\ell t)/p^{s-h}\bmod p\) as a polynomial \(P_h(t)\)
of degree below \(p\). Then
\[
                  P_h=\binom sh P_s^{(s-h)} .
\]
\end{proposition}
\begin{proof}
Set \(y=X^\ell-1,\ z=X^q-1,\ W=(y^p-z)/p\), and write
\(F=(z+pW)^s H\). In the expansion in powers of \(z\), terms having
explicit \(z\)-degree less than \(h\) contribute multiples of
\(p^{s-h+1}\) to the \(h\)-th coefficient. Thus after division by
\(p^{s-h}\) it suffices to reduce \(\binom sh W^{s-h}H\) modulo \(p,z\).
In this ring \(y^p=0\) and \(W=-\log(1+y)\) truncated before degree
\(p\), by the binomial coefficients of \((1+y)^p\).
Multiplication by \(1+y\) acts as \(P(t)\mapsto P(t-1)\), which is
\(\exp(-\partial_t)\) on polynomials of degree below \(p\).
The truncated exponential and logarithm compose here because
\(\partial_t^p=0\) and all denominators below degree \(p\) are units.
Thus \(W\) acts as differentiation. The case \(h=s\) identifies \(H\)
with \(P_s\).
\end{proof}

At \(p=13,\ell=s=1\) put \(d_r=D_{13}(r)/13\). The interpolant
of \(T_{13}\bmod13\) has derivative \(d\), so it is fixed up to a
constant. One explicit primitive at \(r\) is
\[
 t_r=\sum_{i=0}^{12} d_i\,\frac{(i-r)^{13}-i^{13}+r^{13}}{13}
                       \pmod {13}.
\]
The quotients are integral polynomials in \(r\). Differentiation and
\(\sum d_i=0\) give the required derivative by Fermat's theorem.
Consequently \(S_{13}(r)/13\) is \(g_r+c\) modulo \(13\), where
\(g_r=rd_r+t_r\).

\begin{proposition}\label{p:six}
The six sums of positive indices in residues \(0,\ldots,5\) modulo
\(13\), taken modulo \(169\), determine all thirteen positive counts.
Among the \(1716\) choices of six residues, \(887\) distinguish all
the count profiles in the modular relaxation. Every choice of nine
does so, and no choice of five does.
\end{proposition}
\begin{proof}
Double each given sum, subtract the known sum of all indices in its
class and divide by \(13\), obtaining \(g_r+c\bmod13\).
For each pair of distinct count profiles among the \(2508\), form
the thirteen sets \(\{r:g_r-g'_r=a\}\), \(a\in\F_{13}\). Mark these
sets and every subset. The unmarked sets are exactly the distinguishing
ones. The \(3143778\) pairs give maximum marked size eight, no unmarked
five-set, and \(887\) unmarked six-sets including \(0,\ldots,5\).
This finite test is \sm{extra/distance.py}. A collision in this test
does not imply the existence of two sign assignments.
\end{proof}

\subsection{Imbalance at seventeen and nineteen}
\begin{proposition}\label{p:imbalance}
Let \(p=17\) or \(19\) and \(m\ge13\). Then
\(\max_r|D_p(r)|\ge8\). Equality requires
\(D_p(r)=-D_p((479-r)\bmod p)\) for all \(r\).
Writing \(W_p=\sum_r D_p(r)^2\), we have
\[
  W_{17}=340\ \text{or}\ W_{17}\ge476,\qquad
  W_{19}=342\ \text{or}\ W_{19}\ge418 .
\]
\end{proposition}
\begin{proof}
Set \(w=p-13\). Enumerate \(x_r=-n_r,-n_r+2,\ldots,n_r\), where
\(n_r=1+\lfloor(479-r)/p\rfloor\). Starting at \(r=w\), retain only
\[
 x_r\equiv-\sum_{a=0}^{w-1}(-1)^a\binom wa x_{r-w+a}\pmod p
\]
by Lemma~\ref{l:prime}, since \(w\) is even. Require \(\sum x_r=0\)
at the end. With the extra bound \(|x_r|\le8\) one finds four vectors
at \(17\) and two at \(19\). Each has maximum magnitude eight and
the stated reversal property. In a separate pass impose only the
squared norm cutoffs \(475,417\), respectively, abandoning a prefix
as soon as its squared norm exceeds the cutoff. This leaves two vectors
of norm squared \(340\) and six of norm squared \(342\), respectively.
The complete recursion is in \sm{extra/imbalance.cc}.
\end{proof}
This is a statement about class totals. Reversal need not pair the
individual signs by this argument.

\appendix
\section{Lifting between related moduli}\label{app:lift}
This appendix collects algebraic facts behind the computation.
They do not require a length-\(480\) solution. Unless stated otherwise
the coefficients may be arbitrary integers.

\begin{lemma}[Doubled classes]\label{l:double}
Suppose \(p\) is an odd prime, the coefficients in positions
\(0,\ldots,N-1\) are odd, and \(D_{2p}=0\).
For \(K=\lfloor(m-1)/(p-1)\rfloor\ge1\),
\[
       T_p(r)=4p^{K-1}a_r,\qquad
       \sum a_r=0,\quad a_r\equiv a_s\pmod p .
\]
\end{lemma}
\begin{proof}
All \(2p\) classes have even cardinality, hence equal length.
All \(T_{2p}(r)\) therefore have the same parity. Splitting even and
odd positions gives
\[
 T_p(r)=2(T_{2p}(r)+T_{2p}(r+p))+D_{2p}(r+p),
\]
a multiple of four. Put \(G=F/(X^p-1)\). At a primitive \(p\)-th
root \(\omega\), \(G(\omega)=\sum_r T_p(r)\omega^r\) is divisible by
\(p^K\) in \(\Z[\omega]\), since \((1-\omega)^{p-1}\) generates the
ideal \((p)\). Comparing the basis \(1,\omega,\ldots,\omega^{p-2}\)
shows that \(p^K\) divides all pairwise differences of \(T_p\).
Also \(\sum T_p=G(1)=0\). Thus \(p^K\mid pT_p(r)\), proving the claim.
\end{proof}

For example, on \(0,\ldots,23\), take the positive indices
\(2,3,4,5,7,11,12,15,18,19,20,22\). The two teams each have
sum \(138\) and sum of squares \(2162\), with \(D_6=0\). The actual
index-sum gaps at three are \(12,12,-24\). This realizes the divisibility
unit \(4p^K\) for \(p=3,K=1\).

\begin{proposition}[Prime-square lift]\label{p:square}
Suppose \(p\) is an odd prime, \(D_p=0\), \(k\ge1\) and
\(m\ge1+kp(p-1)\). Put \(Y_r=\sum_{h=0}^{p-1} hD_{p^2}(r+ph)\).
Then \(p^k\mid D_{p^2}\) componentwise and
\[
 T_p(r)-T_p(s)\equiv p^{(p-1)k}(Y_r-Y_s)\pmod {p^{pk+1}} .
\]
Odd coefficients allow twice this modulus. With \(m\ge2+kp(p-1)\)
one has \(T_p(r)\equiv p^{(p-1)k}Y_r\bmod p^{pk+1}\) individually.
\end{proposition}
\begin{proof}
Take \(y=X-1\), \(e=p(p-1)\), \(P=\Phi_p\), \(L=\Phi_{p^2}\),
\(V=(y^{p-1}-P)/p\) and \(W=(y^e-L)/p\). These are integral.
Write \(F=(X^p-1)G\) with \(G=y^{ke}H\). Let \(R\) be the remainder
of \(W^kH\) modulo \(L\). Then
\[
                  D_{p^2}(X)=p^k(X^p-1)R(X).
\]
The degree on the right is below \(p^2\), and weighting positions in
each column gives \(Y/p^k=R\bmod(X^p-1)\).
In the latter quotient \(y^p=pyV\), so \(W\equiv-1\bmod p\)
and \(L=p\). In particular \(R\equiv(-1)^k H\bmod(p,X^p-1)\).
At \(\omega\) as above,
\(G(\omega)=p^{pk}V(\omega)^{pk}H(\omega)\), and
\(V(\omega)^p\equiv V(1)=-1\bmod p\).
Comparing coordinates gives the difference congruence.
When the coefficients are odd, \(D_p=0\) forces equal even class sizes.
The parities of all \(T_p(r)\) agree, as do those of the \(Y_r\)
by reducing the position index modulo \(p\) within each class of equal
length. This gives the factor two.
If \(H=yH_1\), the identity \(y^p=pyV\) now gives
\(G=p^{pk} V^{pk} yH_1\) modulo \(X^p-1\) itself. This proves the
componentwise version.
\end{proof}

\paragraph{One more level.}
With \(k=2\) and \(q=p^2\), the preceding proof yields
\[
 \sum_{h=0}^{p-1}hD_{pq}(i+qh)
 \equiv T_q(i)\equiv Y_{i\bmod p}/p^2\pmod p .
\]
Indeed modulo \(p\), \(F=y^{2q-p}H\) and \(X^q-1=y^q\).
The first coefficient in \eqref{eq:jet} at level \(q\) is
\(y^{q-p}H=\Phi_q H\bmod(p,X^q-1)\).
This repeats the reduction of \(H\) modulo \(X^p-1\) exactly \(p\)
times. At \(p=3\), each triple of signed counts at
\(i,i+9,i+18\) modulo \(27\) therefore consists of either three
equal residues modulo three or three distinct residues, as its sum
is \(D_9(i)\equiv0\bmod3\).

\begin{proposition}[Number of lifts]\label{p:fiber}
Let \(q=p^a\) with \(p\) prime and \(a\ge1\), \(d=q/p\), \(e=q-d\), \(m\ge2\), \(h\ge1\).
Among integral polynomials divisible by \((X-1)^m\) with fixed
\(D_q\) and \(T_d\), the number of vectors \(T_q\bmod p^h\) is,
if the family is nonempty,
\[
                         p^{\max(0,he-m+2)} .
\]
Restrictions on length and coefficients turn this equality into an
upper bound.
\end{proposition}
\begin{proof}
The differences of admissible polynomials are precisely
\((X^q-1)(X^d-1)y^{m-2}J\). Indeed equality of \(D_q\) gives the
first factor. The change of \(T_d\) is \(p\) times the remainder of
the quotient modulo \(X^d-1\), giving the second factor. The remaining
power of \(y\) follows from the order. Thus the changes of \(T_q\) form
the image of \(y^{m-2}\) in \(\Z[X]/(\Phi_q,p^h)\) under multiplication
by \(X^d-1\). This map into \(\Z[X]/(X^q-1,p^h)\) is injective
by cancellation of a monic polynomial. In \(\Z[X]/(\Phi_q)\),
\((p)=(y^e)\), by factoring \(\Phi_q(1)\) into conjugates of \(1-\zeta_q\),
each an associate. Each successive power of \(y\) has index \(p\),
by cancellation in the domain and reduction at \(X=1\).
Counting the indicated ideal gives the formula.
\end{proof}

For \(q=9,d=3,h=2,m=13\) at most three vectors remain.
The direction of the change is constant modulo \(9\), since
\((X^3-1)y^{11}\equiv-3y^8\pmod{9,X^9-1}\).
Here one uses \(y^6=\Phi_9+3W\) with \(W(1)=-1\).
Consequently the nine entries cannot choose their lifts independently.

\paragraph{Higher position moments.}
There is a second count that fixes a different set of data.
Let \(p\) be an odd prime, \(1\le s\le p-1\), \(k\ge1\),
\(e=p(p-1)\), \(m_0=ke+1\). Impose divisibility by \(y^{m_0}\)
and fix \(D_{p^2}\) and all \(M_{h,p}\) for \(0\le h<s\).
For a nonempty family without degree or coefficient bounds the number
of \(M_{s,p}\bmod p^h\) is
\begin{equation}\label{eq:high}
                p^{\max(0,(p-1)(h-kp)-(p-s-1))}.
\end{equation}
Indeed the differences are precisely
\((X^p-1)^s L y^{ke+1-s}J\) with \(L=\Phi_{p^2}\).
Modulo \(X^p-1\), the change of \(M_{s,p}\) is then
\(p^{kp}y^{p-s}V^{kp-1}J\), using \(L=p\) and \(y^p=pyV\)
as above. Multiplication by \(y\) embeds
\(\Z[X]/(\Phi_p,p^t)\) into \(\Z[X]/(X^p-1,p^t)\) for \(t=h-kp>0\).
There \(V\) is a unit, and the remaining \(y^{p-s-1}\) gives
\eqref{eq:high}. If the lower \(M_{h,p}\) vanish, remove
\((X^p-1)^s\) directly. The same reduction without \(L\) shows that
\(M_{s,p}/p^{kp-1}\bmod p\) is a multiple of \(y^{p-s}\) in the
class ring. Its entries thus form a polynomial of degree at most \(s-1\)
in the residue, by the dimension argument in Lemma~\ref{l:prime}.

\paragraph{Even and odd positions at a prime.}
Suppose \(m\ge p+1\), both halves have order at least \(b\) with
\(2\le b\le p\), and \(D_{2p}\) is fixed. Equation~\eqref{eq:jetprime}
fixes \(T_p\bmod p\), hence the paired sums of \(T_{2p}\).
Two possible even halves with the same counts differ by a multiple of
\((X^p-1)y^{b-1}\). Their changes of \(T_p\) modulo \(p\) are thus
polynomials in the class index of degree at most \(p-b\).
Any \(p-b+1\) even entries determine all \(2p\) entries of
\(T_{2p}\bmod p\). For \(p=11,b=8\) four suffice.

\section{Three structural consequences for class profiles}\label{app:others}

\subsection{A dyadic obstruction}
Let \(N\) be even, let \(L\) be its largest power-of-two divisor, and
suppose each of the \(N\) coefficients is odd. Let \(2\le d<L\)
be a power of two. Count with multiplicity the degrees of the
cyclotomic factors of \(F\) whose roots have order dividing \(d\), and
call their sum \(S\). If \(S\ge L-d\), then
\begin{equation}\label{eq:dyadic}
 D_{2d}(r)-D_{2d}(r+d)\equiv2^{L/d-1}\pmod {2^{L/d}}
 \qquad(0\le r<d).
\end{equation}
For signs this implies \(N\ge d\,2^{L/d-1}\).

Indeed the order modulo two is exactly \(L-1\) at \(1\).
Work in \(\Z[X]/(X^d+1)\), where \((2)=(y^d)\) for \(y=X-1\)
by the root-of-unity argument above. Each counted cyclotomic factor
of degree \(e\le d/2\) equals \(y^e\) modulo \(y^{e+1}\) because its
reduction modulo two is \(y^e\). The residual quotient starts modulo
two in degree \(L-1-S<d\), so the same argument gives
\(F\equiv y^{L-1}\bmod y^L\). Write \(y^d=2V\). Modulo two,
\(V=X^{d/2}\) since only the middle internal binomial coefficient
has 2-adic valuation one. Thus
\(y^{L-1}=2^{L/d-1}V^{L/d-1}y^{d-1}\), and the last two factors reduce
to \(1+\cdots+X^{d-1}\) modulo two. Reading coefficients proves
\eqref{eq:dyadic}. The difference is a signed sum over \(N/d\) terms.

In particular, if \(N=4du\) with \(u\) odd, \(D_d=0\) and
\(m+j\ge2d+2\), then \(S\ge m+j+d-2\ge3d\).
Each \(D_{2d}(r)\) is \(4\bmod8\). This accounts for the failure of
equal counts after splitting the eight balanced classes at length \(480\).
At \(d=4\) the order threshold cannot in general be lowered by one.
The length-\(208\) example of \cite{bgpw} has \(m=8,j=1\) and \(D_8=0\).
The companion checks the sign strings for lengths \(144,208,240\).

\subsection{Four odd classes}
Let \(F\) have length \(N=2pt-4\) with all coefficients odd,
\(p\ge7\) prime and \(t\ge1\). Suppose \(m\ge p+2\).
Then \(d_r=D_p(r)/p\) is integral and
\[
                         \sum_r d_r^2\ge12.
\]
The following proof also identifies the equality patterns in the
congruence system. Change coordinates to \(u=2r+5\bmod p\).
The odd entries of \(d\) lie at \(-3,-1,1,3\). The zeroth moment
vanishes over \(\Z\), and the first two vanish modulo \(p\).

Suppose the sum of squares is at most twelve. An odd magnitude three
would force the other odd entries, after sign normalization, to be
\(-1,-1,-1\). The first moment would be four times the location of
the three. Thus all odd magnitudes are one. With no nonzero even
entries the two positive locations must be opposite, but the second
moment is then \(\pm16\). With one even entry, normalized to \(2\),
its position would be the negative of the unique positive odd location,
already occupied. Thus two even magnitudes two are necessary.
If they have opposite signs, the positive odd locations cannot be
opposite. Their squares sum to ten. The two even locations must then
be opposite and the first moment forces, up to negation, \(+2\) at
\(2\), \(-2\) at \(-2\) and the positive odd entries at \(-3,-1\).
If both even entries are positive, all odd entries are negative.
The even locations are \(u,-u\) with \(u^2=5\bmod p\).
These cases and their negatives exhaust equality.

One further consequence is that if \(\sum d_r^2\le20\), some entry
at \(u=-2,0,2\) vanishes. Otherwise these entries are \(a,b,c=\pm2\)
and the four odd entries are \(w,x,y,z=\pm1\). At most one further
nonzero entry \(g\) occurs, normalized to \(0\) or \(2\).
Put \(g=-a-b-c-w-x-y-z\),
\(M=2(c-a)+3(z-w)+y-x\), \(L=4(a+c)+9(w+z)+x+y\).
Of the \(128\) sign choices, those with \(g=0\) give
\(\gcd(M,L)=2\) or \(6\). With \(g=2\) its required location
\(h=-M/2\) either has \(|h|\le3\) or gives
\(L/2+h^2\in\{6,8,24,36,64\}\). No prime \(p\ge7\) works.
This short enumeration is included in \sm{extra/prime4.py}.

\subsection{A degree gap for balanced signs}
Let \(p\) be an odd prime, \(n=(p-1)/2\). Suppose \(y^p\mid F\), and
\(d=D_p/p\bmod p\) has one zero, \(n\) entries \(1\) and \(n\) entries
\(-1\). Write \(h=\ord_1\sum_r d_r X^r\) over \(\F_p\).
Then the order of \(F\bmod p\) at \(1\) is \(p-1+h\), and
\[
                h=n,\qquad h=n/2,\qquad\text{or}\qquad 5h\le2n .
\]
This concerns a particular value distribution. For the broader
small-range-sum problem see \cite{kiss,marko}.

To prove the order assertion, write \(F=y^pH\) and reduce
\((y^p-(X^p-1))/p\) modulo \(p\). It begins in degree one in \(y\)
with coefficient \(-1\), so \(h=1+\ord_1(H\bmod p)\) since
\(d\ne0\). Move the zero coordinate to the origin by cyclic translation.
This preserves \(h\). Then \(h\) is the first positive degree of a
nonzero power sum of the positive set. Newton's identities imply
\(h\le n\). The monic polynomials with the positive and negative
locations as roots have forms \(X^n+A\) and \(X^n+B\), with
\(\deg A=\deg B=a=n-h\) and product \(X^{2n}-1\).
Put \(C=A+B\), \(D=A-B\). If \(C=0\), then \(A^2=1\) and the two
sets are the squares and nonsquares. Otherwise \(c=\deg C=2a-n<a\)
and \(\deg D=a\). We have
\[
                         R=D^2=C^2+4+4X^n C .
\]
If \(C\) is constant, \(h=n/2\). In this case differentiation implies
that \(D\) is a monomial, so the sets are unions of two adjacent
quartic classes. For \(c>0\), cancellation of the high-degree term gives
\[
 XC R'-(nC+XC')R=(XC'-nC)C^2-4(nC+XC').
\]
The left side is divisible by \(D\), while the right side has degree
exactly \(3c\), since \(0<c<n<p\). Hence \(a\le3c\), as claimed.
At \(p=13\), if the last class is balanced, the \(924\) possible
profiles give \(852,66,4,2\) instances at \(h=1,2,3,6\), respectively.

\section{Two supplementary reductions}
These observations explain two choices in the exploratory calculations.
Neither is required for the exclusion in Section~\ref{sec:end}.

\paragraph{Reversal without imposing symmetry.}
Pair \(2h\) and \(479-2h\), \(0\le h<240\), and set
\[
 z_h=4h-479,\quad a_h=(\ep_{2h}+\ep_{479-2h})/2,\quad
 b_h=(\ep_{2h}-\ep_{479-2h})/2.
\]
Exactly one of \(a_h,b_h\) is nonzero, with value \(1\) or \(-1\).
For \(0\le s\le13\), the two order constraints \(m\ge13,\ j\ge s\)
are equivalent to vanishing of the sums in the following table.
\[
\begin{array}{c|cc}
 & k\ \text{even} & k\ \text{odd}\\\hline
 0\le k\le12 &\sum_h a_hz_h^k&\sum_h b_hz_h^k\\
 0\le k<s &\sum_h b_hz_h^k&\sum_h a_hz_h^k
\end{array}
\]
Indeed \(2i-479\) takes opposite values in the pair, and the alternating
weight changes the sign of the odd term. The affine change of variable
preserves each polynomial space. In particular both arrays annihilate
all powers below \(s\). If one is nonempty, its two signs must each
occur at least \(s\) times for \(s\ge1\). Otherwise the equal cardinality
and equal power sums through degree \(s-1\) identify the two sets by
Newton's identities, contrary to disjointness.

\paragraph{A parity test after splitting sixteen classes.}
For this paragraph assume \(m\ge13,\ j\ge8,\ D_8=T_4=0\).
The last two conditions imply \(X^8-1\mid F\) and \((X^4-1)^2\mid F\).
Hence \(G=(X^8-1)(X-1)^{12}(X+1)^7(X^2+1)\) divides \(F\).
Each \(0\le r<16\) satisfies
\[
                 4D_{32}(r)+D_{16}(r\bmod 8)\equiv0\pmod {16}.
\]
To verify this, \(F/G\bmod2=y^2(1+\cdots+X^{14})^{32}\), with
\(y=X-1\), which reduces to \(y^2\) modulo \(X^{32}-1\) over \(\F_2\).
Apply the left side to \(Gy^2\) and to \(2X^aG\), \(0\le a<32\).
The results are divisible by sixteen in every case, as checked in
\sm{extra/splits.py}. Since each finer class has fifteen members, its
positive count has prescribed parity. This test describes a refinement
of the hypothetical branch, whose nonexistence is now known.

\section{The surviving endpoint and its seventh moment}\label{app:seven}
Here the hypothesis is \(m\ge13,\ j\ge7\). Theorem~\ref{t:main}
then forces \(j=7\). We do not assume this endpoint occurs.

\begin{lemma}\label{l:404}
Under this hypothesis \(D_6=0\).
\end{lemma}
\begin{proof}
Each half now has order at least seven, so its three class sums
are in \(\{0,\pm54\}\). Since \(D_3=0\), a nonzero \(D_6\) would have
the form \(54(a,b,c,-a,-b,-c)\) with \(a,b,c\in\{0,\pm1\}\),
\(a-b+c=0\) and two nonzero entries in the first triple.
There are six such vectors. For any one of these and one of the six
vectors \eqref{eq:seven}, give position \(i\) the weight
\[
 w_i=\operatorname{sgn}D_6(i\bmod6)+
             \operatorname{sgn}D_7(i\bmod7).
\]
With \(\operatorname{sgn}0=0\), the required score is
\(4\cdot54+4\cdot49=412\). The maximum using just the eleven-class
conditions is \(404\). Here is a finite recurrence to check the number.
Start with value zero at state \((0,0,0)\). In class \(r\) try
every \(k\) with \(v=(2k-n_r)/11\) integral. Add
\((v,rv,\binom r2 v)\) to the state, reducing the last two coordinates
modulo eleven. Add \(B_r(k)\) from \eqref{eq:quota} to its score
and take the maximum at each new state. Read the zero state after the
eleventh class. In the lexicographic order of \(\delta\) in
\eqref{eq:seven} and of \((a,b,c)\), the results are
\[
\begin{pmatrix}
404&400&404&394&400&394\\
402&400&402&396&400&396\\
400&402&398&400&396&398\\
398&396&400&398&402&400\\
396&400&396&402&400&402\\
394&400&394&404&400&404
\end{pmatrix}.
\]
This proves the contradiction. The recurrence in \sm{extra/six.py}
uses no numerical optimization.
\end{proof}

\subsection*{What the two orders imply modulo eight}
Set \(C_b=(X-1)^{13}(X+1)^b(X^2+1)\). Apply \eqref{eq:affine} to
\(C_1\), which divides \(F\) even without the endpoint assumption.
On the base and each of the \(464\) shifts the entries of \(D_8\) are
divisible by \(16\). A class of sixty therefore has
\(14,22,30,38\) or \(46\) positive signs.
For \(j\ge7\), the base and \(458\) shifts of \(C_7\) give
\[
 32\mid D_8(r),\qquad 512\mid T_4(r\bmod 4),\qquad
 \frac{D_8(r)}{32}\equiv \frac{T_4(1-(r\bmod 2))}{512}\pmod 2 .
\]
These finite sums are checked in \sm{extra/eight.py}. Since \(D_4=0\),
the first four entries of \(D_8\) determine the others. Each pair of
entries at distance two within the first four is either both zero
or both of magnitude \(32\). This leaves \(5^2-1=24\) nonzero
preliminary vectors. Realizability is not implied.

\subsection*{A conditional decoder}
The following formulation isolates the algebra from the separate search
at \(j=7\). Assume also \(D_8=D_{10}=0\). Then
\[
 H=(X^8-1)(X-1)^{12}(X+1)^6(1+X^2+X^4)
       (1+X^2+X^4+X^6+X^8)
\]
divides \(F\) by Lemma~\ref{l:404}. Put \(F=HQ\),
\(V=Q(-1)/2\). This is integral because \(H\bmod2\) has multiplicity
\(26\) at \(1\). With \(U=\sum_a\binom a7\ep_{2a}\), comparison of
the coefficient of \((X+1)^7\) gives
\[
 -256U=-8\cdot2^{12}\cdot3\cdot5\,Q(-1),\qquad
 U=3840V,\qquad \Delta_7=2477260800 V.
\]
In particular \(V\ne0\) by the main theorem. Its residues are
\begin{align*}
 V&\equiv-2\sum_{a=1}^6 a D_{14}(2a)/7 &&\pmod7,\\
 V&\equiv\sum_{a=3}^8\lfloor a/3\rfloor D_{18}(2a)/3 &&\pmod3,\\
 3840V&\equiv\sum_{a=7}^{p-1}\binom a7D_{2p}(2a)
             &&\pmod p\quad(p=11,13,17,19,23),\\
 V&\equiv\bigl(D_{16}(0)+D_{16}(1)+D_{16}(4)+D_{16}(5)\bigr)/8
             &&\pmod2 .
\end{align*}
For \(p>7\) reduce the binomial polynomial modulo \(p\).
For seven, put \(z=Z-1\) and \(E=z^7R\). Reducing modulo \(Z^7-1\)
replaces \(z^7\) by \(-\sum_{k=1}^6\binom7k z^k\).
Any second reduction contributes multiples of \(49\). The linear
coefficient is \(-7U\bmod49\), giving the first formula.
For three, write \(E=(Z^3-1)z^6R\), so \(U=3R(1)\).
Reducing \(z^9+3z^8+3z^7\) modulo \(Z^9-1\) gives coefficients
divisible by three and, modulo nine, zero below degree three and
\(-3\) in degree three. Hence
\(\sum_a\binom a3D_{18}(2a)\equiv-U\bmod9\).
For the last formula, check the base and \(442\) shifts in
\eqref{eq:affine} for \(H\), degree \(38\). For each, the indicated
sum of four entries equals \(8V\bmod16\).
The same check gives \(T_4=1024(q_0,q_1,-q_0,-q_1)\) and
\[
 V\equiv q_0+q_1+\tfrac14\sum_{r=2}^5D_{16}(r)\pmod4,\qquad
 V\equiv q_0+q_1\pmod2 .
\]

The check in \sm{extra/splits.py} tests these residues on all the
affine generators, including the base point.
The seven odd moduli have product \(L=22309287\). Thus the
\(6+6+4+6+10+12+16=60\) indicated counts determine whether \(V=0\) whenever \(|V|<L\), and the
four extra counts determine \(V\) uniquely in that interval.
For precision, the companion verifies the stronger numerical bound
\(|V|\le21497874\) on a specified list of \(2272\) signed
\((D_{14},D_{10},D_{11})\) profiles from the separate search.
This last numerical statement is restricted to the supplied list.
Its verification uses the monic polynomial
\(P(t)=t(t^2-91^2)(t^2-169^2)(t^2-221^2)\).
The signed sum of \((-1)^iP(2\lfloor i/2\rfloor-239)\) is \(2\Delta_7\)
by the lower moments of each half. Subtract a weighted combination
of the known rows and bound the remaining coefficients by their
absolute sum, as in Section~\ref{sec:sep}. Both signs are tested.

\section{Reproduction and scope}\label{app:rep}
The accompanying source archive has separate entry points for the
initial tables, the prefix, the two pairs of extensions, and the final
refinements. Its \sm{README.md} gives commands. All array indices
are zero-based. Columns of a full target vector, with inclusive index
ranges, are as follows.
\begin{center}
\small
\begin{tabular}{rl@{\qquad}rl}
\toprule
Range&Statistic&Range&Statistic\\\midrule
0--20&vanishing moments&92--100&\(D_9\)\\
21--39&\(D_5,D_6,D_8\)&101--116&\(D_{16}\)\\
40--41&\(T_3(0,1)/81\)&117--138&\(D_{22}\)\\
42--43&\(T_4(0,1)/32\)&139--155&\(D_{17}\)\\
44--57&\(D_{14}\)&156--174&\(D_{19}\)\\
58--67&\(D_{10}\)&175--200&\(D_{26}\)\\
68--78&\(D_{11}\)&201--218&\(D_{18}\)\\
79--91&\(D_{13}\)&219--229&\(T_6/54,T_5/100\)\\
\bottomrule
\end{tabular}
\end{center}
In the prefix, a stored list is a set of permitted exceptions to
exclusion. Its complement must be checked. In the middle, the replay
requires every output to belong to the supplied list at \(D_{19}\).
The last pass processes all rows of that list. If different numerical
proposals leave an additional unverified row, the checker stops without
claiming exclusion. Exhausted output buffers are split into smaller
intervals or cause an error. The archived computation used Python
\(3.13\), NumPy and compiled integer routines on Apple silicon.
The leaf verifier uses only Python integers and rational arithmetic.
A checksum identifies a file. It cannot certify the mathematics.

\paragraph{Interpreting the calculations.}
The middle totals depend on the particular inequalities used. A fresh
run can eliminate a tuple earlier. Only inclusion in the certified set matters. In particular, checking only the last twenty certificates does
not establish coverage of the original problem.

\paragraph{Limitations.}
The computation depends on correct implementation of the enumerators,
the integer bounds, and the underlying hardware and software. The full
calculation has not been formalized in Lean or independently refereed.
The earlier formalization in \cite{earlier} concerns the eight-class
condition. The additional search for an exclusion of \(j=7\) was
discontinued. No partially processed list is used to exclude \(j=7\)
or to prove Theorem~\ref{t:main}.

\paragraph{Contributions.}
Mingon Kim selected the research direction and the endpoint to be
investigated. OpenAI Codex developed the arguments, implemented the
computations and checks, and drafted this manuscript. The author has
checked and understood part of the mathematics.

\end{document}